\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Integral Brauer--Manin obstructions for superelliptic stacky curves},
  pdfauthor={Ashvin A. Swaminathan},
  pdfkeywords={Stacky curves, superelliptic equations, integral points, Brauer-Manin obstruction, local-global principle, binary forms}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Nm}{Nm}
\DeclareMathOperator{\inv}{inv}
\DeclareMathOperator{\vol}{vol}

\title[Integral Brauer--Manin obstructions for stacky curves]{Integral Brauer--Manin obstructions for superelliptic stacky curves}
\author{Ashvin A. Swaminathan}
\date{January 4, 2027}

\begin{document}
\begin{abstract}
We prove that, for every even integer $m\ge2$ and every integer $N\ge3$ prime to $m$, a positive proportion of integral binary forms $f$ of degree $N$, ordered by the largest absolute value of their coefficients, have the following property. Each takes a nonzero $m$th power value at a real pair and, for every prime $p$, at a pair of $p$-adic integers not both divisible by $p$, but takes no $m$th power value, not even zero, at a pair of coprime integers. For these forms the superelliptic stacky curve $z^m=f(x,y)$ has points over $\R$ and over every $\Z_p$ but no integral point, and this failure of the local-global principle is explained by an integral Brauer--Manin obstruction on the punctured surface $z^m=f(x,y)$ that covers the curve.
The proof is the product of a human--AI collaboration with AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $G$ be an integral binary form of degree $N$ and let $m\ge2$ be an integer prime to $N$. This paper concerns the \emph{primitive} integer solutions of the superelliptic equation $z^m=G(x,y)$, those with $\gcd(x,y)=1$. Darmon and Granville deduced from their Theorem~1 that there are only finitely many such solutions when $G$ has $r\ge3$ distinct simple roots and $m\ge\max(2,7-r)$ \cite[Theorem~1]{DG}, and it is natural to ask how often there are none at all, and whether their absence can be detected by local and cohomological means. The primitive solutions are exactly the integral points of the \emph{superelliptic stacky curve}
\[
 \mathcal Y_G\coloneqq\bigl[\{z^m=G(x,y),\ (x,y)\ne(0,0)\}/\mathbb G_m\bigr],
\]
where $u\in\mathbb G_m$ acts by $(u^mx,u^my,u^Nz)$. When $G$ has nonzero discriminant, the coarse space of $\mathcal Y_G$ is the projective line with a stacky point of order $m$ over each root of $G$, and its genus in the sense of Bhargava and Poonen \cite[\S3]{BP} is $N(m-1)/(2m)$.

For $m=2$ and odd $N$ these questions were settled in large degree in \cite{Sw}. There the author considered the forms of degree $2n+1$ whose leading coefficient $f_0$ is fixed and is neither a square nor minus a square, and proved that for every sufficiently large $n$ most of them fail to represent a square primitively, with a proportion that tends to $1$ as the number of primes dividing the squarefree part of $f_0$ grows \cite[Theorem~1]{Sw}. The proof attaches to each primitive solution a squareclass in the algebra of roots of the form, modified along the branch locus where the associated linear form vanishes \cite[\S3]{Sw}, and counts the resulting classes through integral orbits of a representation of the split odd orthogonal group. The same construction gives the integral Brauer--Manin obstruction. In \cite[\S5]{Sw} the author defined the Brauer--Manin set of $\mathcal Y_G$ through the punctured surface that covers it, and used the descent theorem of Cao, Demarche and Xu for open varieties \cite[Theorem~1.1]{CDX} to show that an obstruction to descent by these quadratic torsors is an integral Brauer--Manin obstruction \cite[Lemma~42]{Sw}. This yields a positive proportion of forms, approaching about $96.7\%$ as the number of primes dividing the squarefree part of $f_0$ grows, for which $\mathcal Y_G$ fails the Hasse principle because of the Brauer--Manin obstruction \cite[Theorem~2]{Sw}. For binary quadratic forms the author also counted the forms for which $z^n=f(x,y)$, or the root stack whose integral points are the primitive solutions of $f(x,y)=\pm z^n$, has points everywhere locally but no integral point \cite[Theorems~1.9 and~1.10]{SwHex}.

In this paper we extend the method of \cite{Sw} to every even exponent $m$ and to every degree $N\ge3$ prime to $m$, with the forms ranging over the full coefficient box. Writing $G(x,y)=\sum_{i=0}^Ng_ix^{N-i}y^i$, we define the height of $G$ by $H(G)\coloneqq\max_i|g_i|$. We call a pair over $\Z_p$ \emph{primitive} if one of its coordinates is a unit, and a real pair primitive if it is nonzero. Let $\mathcal U_G\subset\mathbb A^3_\Z$ be the surface $z^m=G(x,y)$ with the line $x=y=0$ removed, so that $\mathcal U_G(\Z)$ is the set of primitive integral solutions and $\mathcal U_G$ is a $\mathbb G_m$-torsor over $\mathcal Y_G$. Let $U_G$ be the generic fibre of $\mathcal U_G$, put $I_G\coloneqq U_G(\R)\times\prod_p\mathcal U_G(\Z_p)$, and following Colliot-Th\'el\`ene and Xu \cite{CTX} and \cite[\S5]{Sw}, let $I_G^{\Br}$ denote the set of points of $I_G$ orthogonal to the Brauer group $\Br U_G$ under the Brauer--Manin pairing. Every integral point lies in $I_G^{\Br}$, so $I_G^{\Br}=\varnothing$ gives an integral Brauer--Manin obstruction to the existence of primitive solutions.

\begin{theorem}\label{thm:main}
Let $m\ge2$ be even and let $N\ge3$ be prime to $m$. Let $\mathcal S_{m,N}(B)$ be the set of integral binary forms $G$ of degree $N$ with $H(G)\le B$ such that
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item over $\R$ and over every $\Z_p$, the form $G$ takes the value $z^m$ at a primitive pair for some $z\ne0$, and
\item $I_G^{\Br}=\varnothing$.
\end{enumerate}
Then
\[
 \liminf_{B\to\infty}\frac{\#\mathcal S_{m,N}(B)}{(2\lfloor B\rfloor+1)^{N+1}}>0 .
\]
\end{theorem}

For every form $G\in\mathcal S_{m,N}(B)$, the stacky curve $\mathcal Y_G$ has points over $\R$ and over every $\Z_p$ yet possesses no integral point, so the equation $z^m=G(x,y)$ has no solution in coprime integers, even with $z=0$. The local points in~(i) have $z\ne0$ and thus avoid the stacky points of $\mathcal Y_G$, whereas the obstruction in~(ii) excludes integral solutions with $z=0$ as well. Since the denominator counts all integral binary forms of height at most $B$, the proportion is taken among all forms, with every coefficient varying freely and no restriction on the content or the leading coefficient. Moreover, the forms we construct are irreducible over $\Q$.

Theorem~\ref{thm:main} and \cite[Theorems~1 and~2]{Sw} make opposite trades between the size of the family and the range of degrees. By counting global squareclasses, \cite{Sw} controls most forms with a given leading coefficient, but only in large degree: for odd leading coefficient a positive proportion of the forms of each degree at least $11$ have no primitive solution. Theorem~\ref{thm:main} needs no count of global classes, so it holds for all forms in the coefficient box and in every degree $N\ge3$ prime to $m$, including the degrees $3$, $5$, $7$ and $9$ that lie below the range of \cite{Sw}. The price is that our method reaches only the forms cut out by the congruence conditions on the sources and the images of the three substitutions described below, so the proportion in Theorem~\ref{thm:main} is positive but small.

Theorem~\ref{thm:main} lies beyond the genus threshold for the local-global principle. Bhargava and Poonen proved that stacky curves over rings of $S$-integers of genus less than $1/2$ satisfy the local-global principle for integral points, and constructed a stacky curve of genus $1/2$ over $\Z$ that violates it \cite[Theorems~1 and~5]{BP}. For separable $G$ of degree $N\ge3$ the curve $\mathcal Y_G$ has genus at least $3/4$. The companion paper \cite{AM} computes, for every prime $p$ and all $m$ and $N$, the probability that $\mathcal Y_G$ has a $\Z_p$-point when the coefficients of $G$ are independent and Haar distributed on $\Z_p$, and shows that it equals the density of such forms among all integral forms. These local densities are explicit rational numbers that tend quickly to $1$ as $p$ grows, so at any given prime most forms pass the local test, and Theorem~\ref{thm:main} shows that for even $m$ the local tests do not suffice for a positive proportion of all forms. The analogous phenomena for hyperelliptic curves are due to Bhargava, who proved that as the genus grows almost all hyperelliptic curves over $\Q$ have no rational points and almost all everywhere locally soluble ones fail the Hasse principle, and that for each genus $g\ge1$ a positive proportion of the curves $z^2=f(x,y)$ of genus $g$ fail the Hasse principle because of the Brauer--Manin obstruction \cite[Theorem~1, Corollary~2 and Theorem~22]{B}, and to Bhargava, Gross and Wang, who proved that in every genus a positive proportion of locally soluble hyperelliptic curves have no points over any extension of odd degree \cite[Theorem~1]{BGW}. For Thue equations, Akhtari and Bhargava proved that for every fixed nonzero right-hand side a positive proportion of equations of each degree at least three fail the integral Hasse principle, with the forms ordered by the largest absolute value of their coefficients \cite{AB}.

\subsection{Method of proof}\label{sec:method}

We follow the descent strategy of \cite{Sw}. Let $K=\Q(\theta)$ be the field generated by a root of $G$, and let $g_0$ be its leading coefficient. A primitive solution of $z^m=G(x,y)$ gives the element $g_0(x-\theta y)$ of $K$, whose norm is $g_0^{N-1}z^m$. Because $m$ is even and $N$ is odd, this norm is a square, so the squareclass of $g_0(x-\theta y)$ lies in the kernel of the norm on $K^\times/K^{\times2}$. As in \cite[\S3]{Sw}, the same recipe applies to local points at every place after a modification along the branch locus $z=0$, and the resulting local classes are the fibres of a torsor on the punctured surface $\mathcal U_G$ under the restriction of scalars of $\mu_2$ from $K$ to $\Q$. For even $m$ the map $(x,y,z)\mapsto(x,y,z^{m/2})$ carries $z^m=G(x,y)$ to $w^2=G(x,y)$, and our torsor is the pullback of the torsor of \cite{Sw}. By the theorem of Cao, Demarche and Xu \cite[Theorem~1.1]{CDX}, used exactly as in \cite[\S5]{Sw}, every adelic point orthogonal to the Brauer group has local classes arising from a single global squareclass, so producing an obstruction reduces to showing that no global squareclass matches the local classes of an integral adelic point.

Where \cite{Sw} controls the global squareclasses of one form by counting them, we compare three forms sharing the same root field, which requires no information about class groups or units. Starting from one form $F$, the \emph{source}, we consider the three forms
\[
 G_d(x,y)=2^aF\bigl(x,(d-2)x+4y\bigr),\qquad d\in\{0,1,-1\},
\]
with $a\equiv-N\pmod m$, all of which have the root field $K$ of $F$. To compare them, we attach to each the classes of $2^af_0(X-\theta Y)$, where $\theta$ is now a root of $F$, $f_0$ is the leading coefficient of $F$, and $(X,Y)=(x,(d-2)x+4y)$; these differ from the classes above by constant factors and have the same norm property. If all three forms had global squareclasses $\gamma_0,\gamma_1,\gamma_{-1}$ matching the local classes of points of their integral adelic sets, the quotients $\gamma_1/\gamma_0$ and $\gamma_{-1}/\gamma_0$ would lie in $K^\times/K^{\times2}$ and their Hilbert symbols at all places of $K$ would multiply to $1$. We impose conditions on $F$ at the odd primes ensuring that the valuations of the local classes modulo $2$ depend neither on the local point nor on $d$, so that the quotients have even valuation at every odd place. Requiring in addition that $F$ has a single real root forces the quotients to be positive at the unique real place of $K$, because their norms are squares. Their Hilbert symbols are therefore trivial away from the dyadic places, and by reciprocity the product of the symbols at the dyadic places must equal $1$ as well.

The substitutions make this dyadic product equal to $-1$. Because $F$ has no root modulo $2$, every local solution over $\Z_2$ takes a nonzero value, and because $m$ is even, the $2$-adic valuation of this value is even. This pins down the dyadic solutions of $z^m=G_d(x,y)$, forcing both coordinates of $(X,Y)$ to be exactly divisible by $2$ and the slope $Y/X$ to be congruent to $d$ modulo $4$. Up to squares and units congruent to $1$ modulo $4$, the three dyadic classes are therefore $1$, $1-\theta$, and $1+\theta$. Over every finite extension of $\Q_2$, ramified or not, units congruent to $1$ modulo $4$ pair trivially with all units, and since $(1-\theta)+(1+\theta)=2$, the remaining symbol reduces to $(2,(1-\theta)(1+\theta))$. By reciprocity once more, its product over the dyadic places equals $(2,F(1,1)F(1,-1))_{\Q_2}$, which is $-1$ whenever $F(1,1)F(1,-1)\equiv5\pmod8$. Hence one of the three forms has an empty integral Brauer--Manin set.

All three forms must also have local points everywhere, and for $m>2$ this is where the new difficulty lies, since the forms must take nonzero $m$th power values at every place, including the dyadic place where the obstruction is detected. The value $G_d(2,1)=2^{a+N}F(1,d)$ has $2$-adic valuation divisible by $m$, while at odd primes the source has nonroots modulo $p$ yielding unit values. Scaling a primitive pair by a unit $u$ multiplies the value by $u^N$, and since $m$ and $N$ are coprime, every unit is an $m$th power times an $N$th power; hence every value of the form $p^{me}\cdot(\text{unit})$ becomes an $m$th power after such a scaling, without any extraction of roots even at primes dividing $m$. Finally, the sources are defined by finitely many congruence conditions, a condition on the real roots holding on an open box of coefficients, and the condition that $p^2$ does not divide the discriminant at primes $p>N$. By the estimates of Bhargava, Shankar and Wang for square divisors of discriminants \cite[Theorem~5 and Proposition~A.1]{BSW}, the sources have positive density in the coefficient box, and the three substitutions are injective and enlarge the height by a bounded factor.

\subsection{Relation to previous work}\label{sec:previous}

An obstruction of class group type to the solubility of the equations $Cy^d=F(x,z)$ in coprime integers was described by Simon \cite{Simon}. When $(m,N)=(2,3)$, the stacky curve $\mathcal Y_G$ has genus $3/4$ and finite abelian geometric fundamental group, and for such curves Santens proved that the Brauer--Manin obstruction on the stack is the only obstruction to the integral Hasse principle \cite[Theorem~1.1 and Corollary~1.3]{Sa}. In all other cases covered by Theorem~\ref{thm:main}, the genus exceeds one and the primitive solutions are finite in number by the theorem of Darmon and Granville.

\subsection{Organization}
This paper is organized as follows. Section~\ref{sec:setup} fixes the integral models, the Brauer--Manin set, and the properties of Hilbert symbols we need. Section~\ref{sec:sources} introduces the source forms, and Section~\ref{sec:substitutions} constructs the three substitutions and their local points. In Section~\ref{sec:descent}, we carry out the descent and compute the local classes at odd places, while Section~\ref{sec:dyadic} proves the obstruction via the dyadic pairing. Finally, Section~\ref{sec:counting} proves Theorem~\ref{thm:main} by counting the source forms in the coefficient box.

\setcounter{tocdepth}{1}
\tableofcontents
\section{Integral points and the Brauer--Manin set}\label{sec:setup}

This section fixes the integral models, the Brauer--Manin condition and the facts about Hilbert symbols used later. Throughout, $m\ge2$ is even and $N\ge3$ is an integer with $\gcd(m,N)=1$, so that $N$ is odd.

\subsection{The punctured surface}
We write an integral binary form of degree $N$ as
\[
 G(x,y)=\sum_{i=0}^{N}g_ix^{N-i}y^i,\qquad H(G)\coloneqq\max_{0\le i\le N}|g_i|,
\]
and $\Delta(G)$ for its discriminant as a binary form. A pair $(x,y)$ over $\Z_p$ is \emph{primitive} if $x$ or $y$ is a unit, a pair of integers is primitive if $\gcd(x,y)=1$, and a real pair is primitive if it is nonzero. For such $G$ we put
\begin{equation}\label{eq:surface}
 \mathcal U_G\coloneqq\{z^m=G(x,y)\}\setminus\{x=y=0\}\subset\mathbb A^3_{\Z},\qquad
 U_G\coloneqq\mathcal U_G\times_{\Z}\Q,\qquad
 I_G\coloneqq U_G(\R)\times\prod_p\mathcal U_G(\Z_p).
\end{equation}
A point of $\mathcal U_G$ over $\Z_p$ is a triple $(x,y,z)\in\Z_p^3$ with $z^m=G(x,y)$ and $(x,y)$ primitive, since the ideal generated by $x$ and $y$ must be the unit ideal. In the same way $\mathcal U_G(\Z)$ is the set of integral solutions of $z^m=G(x,y)$ with $\gcd(x,y)=1$, and $U_G(\R)$ is the set of real solutions with $(x,y)\ne(0,0)$. In all three cases $z=0$ is allowed.

The surface $\mathcal U_G$ is a $\mathbb G_m$-torsor over the superelliptic stacky curve
\[
 \mathcal Y_G\coloneqq[\mathcal U_G/\mathbb G_m],\qquad u\cdot(x,y,z)\coloneqq(u^mx,u^my,u^Nz),
\]
considered in \cite{AM}. Every $\mathbb G_m$-torsor over $\Z$, over $\Z_p$ and over $\R$ is trivial, so $\mathcal Y_G$ has a point over $\Z$, over $\Z_p$ or over $\R$ exactly when $\mathcal U_G$ does. In particular $\mathcal Y_G(\Z)\ne\varnothing$ if and only if $z^m=G(x,y)$ has a primitive integral solution.

\subsection{The Brauer--Manin condition}
Let $\Br U_G$ be the Brauer group of the generic fibre. For $\mathcal A\in\Br U_G$ and a point $P_v\in U_G(\Q_v)$ we write $\inv_v\mathcal A(P_v)\in\Q/\Z$ for the local invariant of the evaluation of $\mathcal A$ at $P_v$. Following Colliot-Th\'el\`ene and Xu \cite{CTX} and \cite[\S5]{Sw}, we define the \emph{integral Brauer--Manin set} to be
\[
 I_G^{\Br}\coloneqq\Bigl\{(P_v)_v\in I_G:\ \sum_v\inv_v\mathcal A(P_v)=0\ \text{for every }\mathcal A\in\Br U_G\Bigr\}.
\]
The sum is finite for each $\mathcal A$, since $I_G$ is contained in the adelic points of $U_G$. By the reciprocity law of global class field theory the diagonal image of $\mathcal U_G(\Z)$ lies in $I_G^{\Br}$. Thus $I_G^{\Br}=\varnothing$ implies that $z^m=G(x,y)$ has no primitive integral solution, even with $z=0$, and in that case we say that $\mathcal U_G$ has an \emph{integral Brauer--Manin obstruction}.

\subsection{Hilbert symbols}
For a field $L$ of characteristic zero that is a completion of a number field, and $\alpha,\beta\in L^\times$, the quadratic Hilbert symbol $(\alpha,\beta)_L\in\{\pm1\}$ equals $1$ exactly when $\alpha\xi_1^2+\beta\xi_2^2=1$ has a solution $\xi_1,\xi_2\in L$. Over $\R$ the symbol is $-1$ exactly when both entries are negative, and over $\C$ it is always $1$ \cite[(12.4.5)]{Voight}. We use the following standard properties \cite[Lemmas~12.4.3, 12.4.6 and~14.5.3, (12.4.10), (12.4.15) and Corollary~14.6.2]{Voight}.

\begin{lemma}\label{lem:hilbert}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The symbol $(\alpha,\beta)_L$ is symmetric and bimultiplicative, and depends only on the squareclasses of $\alpha$ and $\beta$.
\item If $L$ is nonarchimedean with odd residue characteristic, $\alpha$ is a unit and $\beta\in L^\times$, then $(\alpha,\beta)_L=\chi_L(\bar\alpha)^{v_L(\beta)}$, where $\chi_L$ is the quadratic character of the residue field and $v_L$ is the normalized valuation.
\item For odd integers $\nu$ we have $(2,\nu)_{\Q_2}=(-1)^{(\nu^2-1)/8}$.
\item For a number field $L_0$ and $\alpha,\beta\in L_0^\times$ we have $(\alpha,\beta)_{L_{0,w}}=1$ for all but finitely many places $w$ of $L_0$, and $\prod_w(\alpha,\beta)_{L_{0,w}}=1$.
\end{enumerate}
\end{lemma}

\section{Source forms}\label{sec:sources}

All the forms we count are obtained from forms with a prescribed local behaviour, which we call sources. This section defines them and establishes the properties of their reductions that are used at odd primes.

\begin{lemma}\label{lem:irreducibles}
For every prime $p$ and every $N\ge1$ there is a monic irreducible polynomial of degree $N$ over $\F_p$.
\end{lemma}

\begin{proof}
An element of $\F_{p^N}$ whose minimal polynomial over $\F_p$ has degree less than $N$ lies in a subfield $\F_{p^i}$ with $i\mid N$ and $i<N$, hence with $i\le\lfloor N/2\rfloor$. These subfields together have at most $\sum_{i=1}^{\lfloor N/2\rfloor}p^i<p^N$ elements. Some element of $\F_{p^N}$ therefore has degree $N$, and its minimal polynomial has the required properties.
\end{proof}

\begin{definition}\label{def:source}
A \emph{source} is an integral binary form $F(X,Y)=\sum_{i=0}^Nf_iX^{N-i}Y^i$ of degree $N$ with the following properties.
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=*]
\item\label{S1} $F$ has exactly one real root in $\mathbb P^1(\R)$.
\item\label{S2} $F\equiv X^N+X^{N-1}Y+2X^{N-2}Y^2+Y^N\pmod 8$.
\item\label{S3} For every odd prime $p\le N$, the reduction of $F$ modulo $p$ is $Y^N\phi_p(X/Y)$, where $\phi_p\in\F_p[T]$ is a monic irreducible polynomial of degree $N$, fixed once and for all for each such $p$, which exists by Lemma~\ref{lem:irreducibles}.
\item\label{S4} For every prime $p>N$ we have $p^2\nmid\Delta(F)$.
\end{enumerate}
\end{definition}

We write $f_0=F(1,0)$ for the leading coefficient. Condition~\ref{S3} applies in particular at the prime $p=3$, since $N\ge3$.

\begin{lemma}\label{lem:sourcebasic}
Let $F$ be a source. Then $F$ is irreducible over $\Q$, it has no root in $\mathbb P^1(\F_2)$, and
\begin{equation}\label{eq:mod8}
 \bigl(f_0,\,F(1,1),\,F(1,-1)\bigr)\equiv(1,5,1)\pmod8.
\end{equation}
\end{lemma}

\begin{proof}
By \ref{S2}, the reduction of $F$ modulo $2$ is $X^N+X^{N-1}Y+Y^N$, which takes the value $1$ at $(1,0)$, at $(0,1)$ and at $(1,1)$. The congruences \eqref{eq:mod8} follow from \ref{S2} by evaluation, using that $N$ is odd: the four monomials contribute $1,1,2,1$ at $(1,1)$ and $1,-1,2,-1$ at $(1,-1)$.

Suppose that $F=F_1F_2$ with $F_1,F_2$ rational forms of positive degree. By Gauss's lemma we may take $F_1$ and $F_2$ integral. Their leading coefficients multiply to $f_0$, which is prime to $3$ by \ref{S3}, so reduction modulo $3$ gives a factorization of $Y^N\phi_3(X/Y)$ into forms of the same positive degrees. This contradicts the irreducibility of $\phi_3$.
\end{proof}

Let $F$ be a source. By Lemma~\ref{lem:sourcebasic} it is separable, and we write
\begin{equation}\label{eq:rootfield}
 K\coloneqq\Q(\theta),\qquad F(\theta,1)=0,\qquad F(X,Y)=f_0\Nm_{K/\Q}(X-\theta Y),
\end{equation}
where the norm of a linear form with coefficients in $K$ is the product of its conjugates. The field $K$ has degree $N$, and by \ref{S1} it has exactly one real place, because $(1:0)$ is not a root.

\begin{lemma}\label{lem:oddreduction}
Let $F$ be a source and let $p$ be an odd prime. The reduction of $F$ modulo $p$ is nonzero and has a nonroot in $\mathbb P^1(\F_p)$. If $(X,Y)\in\Z_p^2$ is primitive and $p^2\mid F(X,Y)$, including the case $F(X,Y)=0$, then the reduction of $(X:Y)$ is a simple root of the reduction of $F$.
\end{lemma}

\begin{proof}
For $p\le N$ the reduction $Y^N\phi_p(X/Y)$ is nonzero and has no root in $\mathbb P^1(\F_p)$, since $\phi_p$ is irreducible of degree $N\ge3$ and monic. Thus $F(X,Y)$ is a unit for every primitive pair and there is nothing more to prove.

Let $p>N$. The discriminant is a form of degree $2N-2\ge2$ in the coefficients, so if all coefficients of $F$ were divisible by $p$ then $p^2$ would divide $\Delta(F)$, contrary to \ref{S4}. A nonzero form of degree $N$ has at most $N<p+1$ roots in $\mathbb P^1(\F_p)$, which gives a nonroot.

Now let $(X,Y)$ be primitive with $p^2\mid F(X,Y)$. Complete the column $(X,Y)^{\top}$ to a matrix $\Gamma\in\mathrm{GL}_2(\Z_p)$, and write
\[
 F\circ\Gamma=\sum_{i=0}^Nb_iX^{N-i}Y^i,\qquad b_0=F(X,Y).
\]
The discriminant is the product of the squared determinants of pairs of linear factors, so it satisfies $\Delta(F\circ\Gamma)=(\det\Gamma)^{N(N-1)}\Delta(F)$, and $\det\Gamma$ is a unit. When $b_0=0$ the form $F\circ\Gamma$ equals $Y\cdot E$ with $E=\sum_{i\ge1}b_iX^{N-i}Y^{i-1}$, and the same product formula gives $\Delta(YE)=E(1,0)^2\Delta(E)=b_1^2\Delta(E)$. As an integral polynomial in the coefficients, the discriminant therefore lies in the ideal generated by $b_0$ and $b_1^2$. If $(X:Y)$ reduced to a multiple root, then $(1:0)$ would be a multiple root of the reduction of $F\circ\Gamma$, so $p\mid b_1$, and together with $p^2\mid b_0$ this would give $p^2\mid\Delta(F)$, contrary to \ref{S4}. Since $p\mid b_0$, the reduction of $(X:Y)$ is a root, hence a simple root.
\end{proof}

\section{Three substitutions}\label{sec:substitutions}

From each source we construct three forms with primitive local $m$th power values everywhere. The dyadic points of these forms are confined to prescribed directions, which is what the obstruction will use.

Let $0\le a<m$ be the integer with $a\equiv-N\pmod m$. It is odd, because $m$ is even and $N$ is odd. Put $r\coloneqq2^a$, and for $d\in\{0,1,-1\}$ define
\begin{equation}\label{eq:substitution}
 M_d(x,y)\coloneqq\bigl(x,\,(d-2)x+4y\bigr),\qquad G_d\coloneqq r\,F\circ M_d .
\end{equation}
We always write $(X,Y)\coloneqq M_d(x,y)$, so that $G_d(x,y)=rF(X,Y)$. The matrix of $M_d$ has determinant $4$.

\begin{lemma}\label{lem:local}
Let $F$ be a source and $d\in\{0,1,-1\}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Over $\R$ and over every $\Z_p$, the form $G_d$ takes the value $z^m$ at a primitive pair for some nonzero $z$.
\item Every point $(x,y,z)\in\mathcal U_{G_d}(\Z_2)$ satisfies
\begin{equation}\label{eq:dyadic}
 X=2A,\qquad Y=2At,\qquad A\in\Z_2^\times,\ t\in\Z_2,\qquad A\equiv1\pmod4,\qquad t\equiv d\pmod4 .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We first show that in~(i) it suffices to find a primitive pair whose value is $p^{me}u$ with $e\ge0$ and $u\in\Z_p^\times$. Choose integers $i_1,i_2$ with $i_1m+i_2N=1$, which is possible since $\gcd(m,N)=1$. The pair $u^{-i_2}(x,y)$ is again primitive, and
\[
 G_d\bigl(u^{-i_2}(x,y)\bigr)=u^{-i_2N}p^{me}u=p^{me}u^{i_1m}=\bigl(p^eu^{i_1}\bigr)^m .
\]
This argument extracts no roots of units, so it applies also at the primes dividing $m$.

Let $p$ be odd. By Lemma~\ref{lem:oddreduction} there is a primitive pair $(X,Y)$ with $F(X,Y)$ a unit. Since $M_d$ is invertible modulo $p$, this pair is $M_d(x,y)$ for a primitive pair $(x,y)$, and $G_d(x,y)=rF(X,Y)$ is a unit. At $p=2$ take $(x,y)=(2,1)$, so that $(X,Y)=(2,2d)$ and
\[
 G_d(2,1)=2^{a+N}F(1,d).
\]
Here $F(1,d)$ is odd by~\eqref{eq:mod8} and $m\mid a+N$, as required. Over $\R$, the value $G_d(2,1)$ is nonzero; replacing $(2,1)$ by $(-2,-1)$ if necessary makes it positive, because $N$ is odd, and a positive real number is an $m$th power.

For~(ii), let $(x,y,z)\in\mathcal U_{G_d}(\Z_2)$ and put $j\coloneqq\min(v_2(X),v_2(Y))$. We have $x=X$ and $4y=Y-(d-2)X$, so if $8$ divided both $X$ and $Y$ then $x$ and $y$ would both be even. Hence $j\le2$. Since $F$ has no root in $\mathbb P^1(\F_2)$, the value $F(X/2^j,Y/2^j)$ is odd, and
\[
 v_2\bigl(G_d(x,y)\bigr)=a+Nj .
\]
In particular $z\ne0$. The value is an $m$th power and $m$ is even, so $a+Nj$ is even. As $a$ and $N$ are odd, $j$ is odd, and therefore $j=1$. If $4\mid x$, then $4\mid X$ and $4\mid Y=(d-2)x+4y$, which contradicts $j=1$. Hence $A\coloneqq X/2=x/2$ is a unit, and $y$ is odd because $(x,y)$ is primitive. Therefore the slope satisfies
\[
 t\coloneqq\frac{Y}{2A}=d-2+\frac{2y}{A}\equiv d\pmod4 .
\]
Finally $G_d(x,y)/2^{a+N}=F(A,At)=A^NF(1,t)$ is a unit $m$th power, hence a square, hence congruent to $1$ modulo $4$. Since $t\equiv d\pmod4$, the congruences~\eqref{eq:mod8} give $F(1,t)\equiv F(1,d)\equiv1\pmod4$, so $A^N\equiv1\pmod4$, and $A\equiv1\pmod4$ because $N$ is odd.
\end{proof}

\section{Descent by quadratic torsors}\label{sec:descent}

We attach to every local point of $\mathcal U_{G_d}$ a squareclass in the algebra of roots of the source, following the construction of \cite[\S3]{Sw} for $m=2$, and show as in \cite[\S5]{Sw} that every point of the integral Brauer--Manin set has classes coming from one global squareclass. We then compute the valuations of such a global class at odd places.

\subsection{The descent class}
We fix a source $F$ and an index $d\in\{0,1,-1\}$, take the field $K$ and the root $\theta$ as in~\eqref{eq:rootfield}, and define
\begin{equation}\label{eq:ell}
 h\coloneqq rf_0,\qquad \ell\coloneqq X-\theta Y,\qquad \ell^*\coloneqq G_d/\ell,
\end{equation}
regarded as binary forms in $(x,y)$ with coefficients in $K$. Thus $G_d=h\Nm_{K/\Q}(\ell)$ by~\eqref{eq:rootfield}, and $\ell^*$ is $h$ times the product of the conjugates of $\ell$ other than $\ell$ itself. The constant $h$ is the same for all three values of $d$, although it need not be the leading coefficient of $G_d$.

For a field $k\supseteq\Q$ we write $K_k\coloneqq K\otimes_\Q k$, which is a product of fields. For $P\in U_{G_d}(k)$ we define $\delta_d(P)\in K_k^\times/K_k^{\times2}$ by choosing, separately in each field factor of $K_k$, the representative
\begin{equation}\label{eq:class}
 \delta_d(P)\coloneqq
 \begin{cases}
 [h\,\ell(P)] & \text{if }\ell(P)\ne0,\\
 [h/\ell^*(P)] & \text{if }\ell(P)=0 .
 \end{cases}
\end{equation}

\begin{lemma}\label{lem:classwd}
For every field $k\supseteq\Q$ and $P\in U_{G_d}(k)$, the recipe~\eqref{eq:class} defines an element of $K_k^\times/K_k^{\times2}$ whose norm to $k^\times/k^{\times2}$ is trivial. At most one field factor of $K_k$ uses the second case, and that factor is a copy of $k$.
\end{lemma}

\begin{proof}
Over an algebraic closure the linear factors of $G_d$ are pairwise nonproportional, because $F$ is separable and $M_d$ is invertible. Suppose that a conjugate of $\ell$ vanishes at $P=(x,y,z)$. Then $(X,Y)\ne(0,0)$ forces $Y\ne0$, and $X/Y$ is a root of $F(T,1)$ lying in $k$. Exactly one conjugate vanishes, it is defined over $k$, and it corresponds to a field factor of $K_k$ of degree one over $k$. In that factor the value $\ell^*(P)$ is $h$ times the product of the other conjugates of $\ell$ at $P$, which is nonzero. Hence every representative in~\eqref{eq:class} is invertible.

If $\ell(P)$ is invertible in $K_k$, the norm of $h\ell(P)$ is $h^N\Nm(\ell(P))=h^{N-1}G_d(P)=h^{N-1}z^m$, a square because $N-1$ and $m$ are even. At a branch point, let $\ell_1,\dots,\ell_N$ be the conjugates of $\ell$ and let $\ell_{1}$ vanish at $P$. The norm of the representative is
\[
 h^{N-1}\prod_{i\ge2}\ell_i(P)\cdot\frac{h}{h\prod_{i\ge2}\ell_i(P)}=h^{N-1},
\]
again a square.
\end{proof}

A tuple $(P_v)_v\in I_{G_d}$ is \emph{compatible} if there is a class $\gamma_d\in K^\times/K^{\times2}$ whose image in $K_{\Q_v}^\times/K_{\Q_v}^{\times2}$ equals $\delta_d(P_v)$ for every place $v$ of $\Q$. We then say that $\gamma_d$ is compatible with the tuple.

\subsection{Descent}
The recipe~\eqref{eq:class} is the fibre of a torsor under a group of multiplicative type on the whole punctured surface, including the branch locus. For such torsors the descent theorem of Cao, Demarche and Xu shows, exactly as in the proof of \cite[Lemma~42]{Sw}, that every point of the integral Brauer--Manin set of $\mathcal U_{G_d}$ is compatible in this sense.

\begin{proposition}\label{prop:descent}
Let $F$ be a source and $d\in\{0,1,-1\}$. Every tuple in $I_{G_d}^{\Br}$ is compatible.
\end{proposition}

\begin{proof}
We first check that $U_{G_d}$ is smooth and geometrically integral. At a point with $z\ne0$ the derivative of $z^m-G_d(x,y)$ with respect to $z$ is nonzero. At a point with $z=0$ we have $G_d(x,y)=0$ with $(x,y)\ne(0,0)$, so a single simple linear factor vanishes there and the gradient of $G_d$ is nonzero. Over $\overline{\Q}[x,y]$ the polynomial $z^m-G_d$ is irreducible by Eisenstein's criterion at a linear factor of $G_d$, which divides $G_d$ exactly once. Thus $U_{G_d}$ is a nonempty open subscheme of an integral affine variety.

Let $U_K\coloneqq U_{G_d}\times_\Q K$. The open sets $D(\ell)$ and $D(\ell^*)$ cover $U_K$. Indeed, if $\ell$ and $\ell^*$ both vanished at a point, then $\ell$ and another linear factor would vanish there, forcing $x=y=0$ by nonproportionality. On these open sets consider the $\mu_2$-torsors
\[
 s^2=h\ell\quad\text{on }D(\ell),\qquad s'^2=h/\ell^*\quad\text{on }D(\ell^*).
\]
On $D(\ell)\cap D(\ell^*)$ the function $z$ is invertible and $\ell\ell^*=G_d=z^m$, so $h\ell=(z^{m/2})^2\,h/\ell^*$. Gluing by $s=z^{m/2}s'$ gives a $\mu_2$-torsor $\mathcal T\to U_K$. Its fibre at a point of $U_K$ over a field is the squareclass of $h\ell$ or of $h/\ell^*$ at that point, so for $P\in U_{G_d}(k)$ the fibre of $\mathcal T$ over the corresponding point of $U_K(K_k)$ has class $\delta_d(P)$, computed in each field factor.

Let $\mathbf S\coloneqq\operatorname{R}_{K/\Q}\mu_2$, a finite group of multiplicative type over $\Q$. Let $\mathcal T'\to U_{G_d}$ be the restriction of scalars of $\mathcal T$ along the finite \'etale map $U_K\to U_{G_d}$. On affine open sets it exists, being defined by expanding the equations of $\mathcal T$ in a $\Q$-basis of $K$ and equating coefficients, and these constructions agree on overlaps because they represent the same functor. It is a torsor under $\mathbf S$: after a base change splitting $K$ it becomes the product of the conjugates of $\mathcal T$, with componentwise action. For $P\in U_{G_d}(k)$ the fibre class of $\mathcal T'$ lies in
\[
 H^1(k,\mathbf S)=H^1(K_k,\mu_2)=K_k^\times/K_k^{\times2},
\]
and it equals $\delta_d(P)$. To see this, base change to $K$ and project the structure group to $\mu_2$ along the multiplication map $K\otimes_\Q K\to K$, which geometrically keeps the coordinate indexed by the identity embedding. The projection commutes with localization at each place $w\mid v$ of $K$, and after fixing $K\hookrightarrow K_w$ it recovers the fibre of $\mathcal T$ at $P_v$ over $K_w$. The resulting two-element torsor over a field is obtained by adjoining a square root, and the split torsor corresponds to the trivial class, since the characteristic is zero.

We now apply the descent theorem of Cao, Demarche and Xu \cite[Theorem~1.1]{CDX}, see also \cite[Proposition~3.1]{HS}, in its specialization to the full Brauer group. Let $V$ be a smooth geometrically integral variety over $\Q$, let $\mathbf H$ be a group of multiplicative type over $\Q$, and let $\pi\colon\mathcal W\to V$ be a torsor under $\mathbf H$. For every subgroup of $\Br V$ containing the kernel of $\pi^*\colon\Br V\to\Br\mathcal W$, and in particular for $\Br V$ itself, the adelic points of $V$ orthogonal to that subgroup are contained in the union, over $\tau\in H^1(\Q,\mathbf H)$, of the images of the adelic points of the twists $\pi_\tau\colon\mathcal W^\tau\to V$. An adelic point $(P_v)_v$ lies in the image of $\mathcal W^\tau(\mathbb A_\Q)$ exactly when, at every place $v$, the fibre class of $\mathcal W$ at $P_v$ in $H^1(\Q_v,\mathbf H)$ is the localization of $\tau$. We apply this to $V=U_{G_d}$, $\mathbf H=\mathbf S$ and $\mathcal W=\mathcal T'$, whose hypotheses were verified above, and note that $I_{G_d}$ consists of adelic points of $U_{G_d}$. Hence for $(P_v)_v\in I_{G_d}^{\Br}$ there is a class $\gamma_d\in H^1(\Q,\mathbf S)=K^\times/K^{\times2}$ whose localization at every $v$ is the fibre class of $\mathcal T'$ at $P_v$, which is $\delta_d(P_v)$. No integral model of the twisted torsor is needed.
\end{proof}

\subsection{Valuations at odd places}
We now compute the parity of the valuations of a compatible class at the places of $K$ above odd primes, where each place $w$ is given the valuation $v_w$ with value group $\Z$. The answer depends only on the source, and not on the local points or on $d$.

\begin{lemma}\label{lem:oddparity}
Let $F$ be a source, $d\in\{0,1,-1\}$, and let $\gamma_d$ be compatible with a tuple in $I_{G_d}$. Then $\gamma_d$ is positive at the real place of $K$, and at every place $w$ of $K$ above an odd prime
\begin{equation}\label{eq:parity}
 v_w(\gamma_d)\equiv v_w(h)+\min\bigl(0,v_w(\theta)\bigr)\pmod2 .
\end{equation}
In particular both conditions are independent of the tuple and of $d$.
\end{lemma}

\begin{proof}
At infinity, $K_\R$ is the product of one copy of $\R$ and $(N-1)/2$ copies of $\C$. The complex components have positive norms, and the total norm of $\delta_d(P_\infty)$ is a square by Lemma~\ref{lem:classwd}. Hence the real component of $\delta_d(P_\infty)$ is positive.

Let $p$ be odd and let $(x,y,z)$ be the component of the tuple at $p$. The pair $(X,Y)=M_d(x,y)$ is primitive, since $M_d$ is invertible modulo $p$. For each $w\mid p$ put $\eta_w\coloneqq1$ if $v_w(\theta)\ge0$ and $\eta_w\coloneqq\theta$ otherwise, and let $\eta\coloneqq(\eta_w)_{w\mid p}\in K_{\Q_p}$. Then each linear form $(X-\theta Y)/\eta_w$ has $w$-integral coefficients, one of which is a unit. Taking the product over all embeddings in a common splitting field gives
\[
 F(X,Y)=f_0\Nm(\eta)\cdot\Nm\bigl((X-\theta Y)/\eta\bigr).
\]
The second factor is a binary form over $\Z_p$ whose reduction is a product of nonzero linear forms over the residue field of the splitting field, hence nonzero. Since the reduction of $F$ is nonzero by Lemma~\ref{lem:oddreduction}, the scalar $f_0\Nm(\eta)$ is a unit. As $r$ is a unit at $p$, we have $v_p(h)=v_p(f_0)$, and the norm of the element $h\eta\in K_{\Q_p}$ has valuation
\begin{equation}\label{eq:baseline}
 v_p\bigl(\Nm(h\eta)\bigr)=Nv_p(h)+v_p(\Nm\eta)=(N-1)v_p(f_0),
\end{equation}
which is even. Note that $v_w(h\eta_w)=v_w(h)+\min(0,v_w(\theta))$ is the right side of~\eqref{eq:parity}.

If $F(X,Y)$ is a unit, then no normalized factor $(X-\theta Y)/\eta_w$ vanishes modulo the maximal ideal, so $\ell(P)=\eta_w\cdot(\text{unit})$ in every factor $K_w$, and~\eqref{eq:class} gives $v_w(\delta_d(P))\equiv v_w(h\eta_w)$ at every place $w$ of $K$ above $p$.

Otherwise $p\mid F(X,Y)$. Since $z^m=rF(X,Y)$ with $r$ a unit and $m\ge2$, either $z=0$ or $v_p(z)\ge1$, and in both cases $p^2\mid F(X,Y)$. By Lemma~\ref{lem:oddreduction} the reduction of $(X:Y)$ is a simple root of the reduction of $F$, so exactly one of the normalized geometric linear factors vanishes at $(X,Y)$ modulo the maximal ideal. For embeddings belonging to the same completion $K_w$ this vanishing occurs simultaneously, since embeddings over $\Q_p$ preserve the valuation of the normalized evaluation. Hence the exceptional completion $K_{w_0}$ has degree one over $\Q_p$. On every other factor the previous paragraph applies and gives the parity $v_w(h\eta_w)$. The total norm of $\delta_d(P)$ is a square by Lemma~\ref{lem:classwd}, also when~\eqref{eq:class} uses the second case, and the norm of $h\eta$ has even valuation by~\eqref{eq:baseline}. Writing $n_w$ for the residue degree of $K_w$, we have
\[
 v_p(\Nm\,\alpha)=\sum_{w\mid p}n_wv_w(\alpha_w)\qquad(\alpha\in K_{\Q_p}^\times).
\]
Comparing this for $\delta_d(P)$ and $h\eta$, the two sums agree modulo $2$ and their terms agree for $w\ne w_0$, so they agree for $w_0$ as well, because $n_{w_0}=1$. Since $\gamma_d$ localizes to $\delta_d(P)$, this proves~\eqref{eq:parity}.
\end{proof}

\section{The dyadic pairing and the obstruction}\label{sec:dyadic}

We now show that the three forms attached to a source cannot all have compatible tuples. The argument compares a Hilbert-symbol product above $2$, which the substitutions force to be $-1$, with the value $1$ that reciprocity and Lemma~\ref{lem:oddparity} impose.

\begin{lemma}\label{lem:principal}
Let $L$ be a finite extension of $\Q_2$ with ring of integers $\mathcal O_L$. For every $\omega\in\mathcal O_L$ and every unit $\beta\in\mathcal O_L^\times$ we have $(1+4\omega,\beta)_L=1$.
\end{lemma}

\begin{proof}
We solve $(1+4\omega)\xi_1^2+\beta\xi_2^2=1$ with $\xi_1=1+2\zeta$ and $\xi_2=2\psi$. After division by $4$ the equation becomes
\[
 \omega+\beta\psi^2+(1+4\omega)(\zeta+\zeta^2)=0 .
\]
The residue field of $L$ is finite of characteristic two, so squaring is a bijection on it, and we may choose $\psi\in\mathcal O_L$ with $\omega+\beta\psi^2$ in the maximal ideal. The resulting polynomial in $\zeta$ then vanishes at $\zeta=0$ modulo the maximal ideal, and its derivative $(1+4\omega)(1+2\zeta)$ is a unit there. By Hensel's lemma it has a root $\zeta\in\mathcal O_L$.
\end{proof}

\begin{lemma}\label{lem:dyadic}
Let $F$ be a source, and suppose that for each $d\in\{0,1,-1\}$ the class $\gamma_d$ is compatible with a tuple in $I_{G_d}$. Then
\[
 \prod_{w\mid2}\Bigl(\frac{\gamma_1}{\gamma_0},\frac{\gamma_{-1}}{\gamma_0}\Bigr)_{K_w}=-1 .
\]
\end{lemma}

\begin{proof}
Put $\lambda_d\coloneqq1-d\theta$ for $d\in\{0,1,-1\}$. Since $f_0$ is odd, $\theta$ is integral at every place $w\mid2$. The norms of $\lambda_1$ and $\lambda_{-1}$ are $F(1,1)/f_0$ and $F(1,-1)/f_0$, which are odd by~\eqref{eq:mod8}, so $\lambda_1$ and $\lambda_{-1}$ are units at every $w\mid2$.

Let $(x,y,z)$ be the dyadic component of the tuple for $d$, and write it as in~\eqref{eq:dyadic}. The value $G_d(x,y)$ is nonzero, so $\ell(P)=2A(1-\theta t)$ is invertible and
\[
 h\ell(P)=2^{a+1}f_0A(1-\theta t).
\]
Since $a+1$ is even, $\delta_d(P)$ is represented by $f_0A(1-\theta t)$, and by~\eqref{eq:mod8} and~\eqref{eq:dyadic} this is congruent to $\lambda_d$ modulo $4\mathcal O_{K_w}$ for each $w\mid2$. As $\lambda_d$ is a unit, the localization of $\gamma_d$ at $w$ is $\lambda_d(1+4\omega_d)$ for some integral $\omega_d$. Therefore
\[
 \frac{\gamma_1}{\gamma_0}=\lambda_1(1+4\omega),\qquad \frac{\gamma_{-1}}{\gamma_0}=\lambda_{-1}(1+4\omega')
\]
in $K_w^\times/K_w^{\times2}$ with $\omega,\omega'$ integral. By Lemma~\ref{lem:hilbert}(i) and Lemma~\ref{lem:principal}, the local symbol in the assertion equals $(\lambda_1,\lambda_{-1})_{K_w}$.

Since $\lambda_1+\lambda_{-1}=2$, we have $(\lambda_1/2,\lambda_{-1}/2)_{K_w}=1$, taking $\xi_1=\xi_2=1$, and $(2,2)_{K_w}=1$, taking $\xi_1=\xi_2=1/2$. Expanding the first identity by bimultiplicativity gives
\[
 (\lambda_1,\lambda_{-1})_{K_w}=(2,\lambda_1\lambda_{-1})_{K_w}.
\]
We evaluate the product of these symbols over $w\mid2$ by reciprocity. Put
\[
 \mathcal D\coloneqq\Nm_{K/\Q}(\lambda_1\lambda_{-1})=\frac{F(1,1)F(1,-1)}{f_0^2}.
\]
Let $p$ be an odd prime and let $w\mid p$ have residue degree $n_w$. The quadratic character of $\F_{p^{n_w}}$ restricted to $\F_p^\times$ is the $n_w$th power of that of $\F_p$, because $(p^{n_w}-1)/(p-1)=1+p+\dots+p^{n_w-1}$ is congruent to $n_w$ modulo $2$. Lemma~\ref{lem:hilbert}(ii) therefore gives
\[
 \prod_{w\mid p}(2,\lambda_1\lambda_{-1})_{K_w}
 =\Bigl(\frac2p\Bigr)^{\sum_{w\mid p}n_wv_w(\lambda_1\lambda_{-1})}
 =\Bigl(\frac2p\Bigr)^{v_p(\mathcal D)}=(2,\mathcal D)_{\Q_p},
\]
using $v_p(\Nm\alpha)=\sum_{w\mid p}n_wv_w(\alpha)$. At the archimedean places of $K$ and of $\Q$ all symbols with first entry $2$ are trivial, since $2$ is positive. Hilbert reciprocity over $K$ and over $\Q$, Lemma~\ref{lem:hilbert}(iv), now gives
\[
 \prod_{w\mid2}(2,\lambda_1\lambda_{-1})_{K_w}=\prod_{p\ \mathrm{odd}}(2,\mathcal D)_{\Q_p}=(2,\mathcal D)_{\Q_2}=\bigl(2,F(1,1)F(1,-1)\bigr)_{\Q_2}.
\]
By~\eqref{eq:mod8} the integer $F(1,1)F(1,-1)$ is congruent to $5$ modulo $8$, and Lemma~\ref{lem:hilbert}(iii) shows that the symbol is $-1$.
\end{proof}

\begin{proposition}\label{prop:obstruction}
For every source $F$ there is $d\in\{0,1,-1\}$ such that $I_{G_d}^{\Br}=\varnothing$. In particular $z^m=G_d(x,y)$ has no primitive integral solution, even with $z=0$.
\end{proposition}

\begin{proof}
Suppose that $I_{G_d}^{\Br}$ is nonempty for every $d$. By Proposition~\ref{prop:descent} there are classes $\gamma_d$ compatible with tuples in $I_{G_d}$, and Lemma~\ref{lem:dyadic} applies to them. On the other hand, by Lemma~\ref{lem:oddparity} the two quotients $\gamma_1/\gamma_0$ and $\gamma_{-1}/\gamma_0$ have even valuation at every place of $K$ above an odd prime, so after removing even powers of a uniformizer both are units there, and their Hilbert symbol is $1$ by Lemma~\ref{lem:hilbert}(ii). Both quotients are positive at the real place, so their symbol is $1$ there, and symbols at complex places are trivial. Hilbert reciprocity in $K$ then forces the product of the symbols over $w\mid2$ to be $1$, contradicting Lemma~\ref{lem:dyadic}. The last assertion holds because $\mathcal U_{G_d}(\Z)$ lies in $I_{G_d}^{\Br}$.
\end{proof}

\section{Counting}\label{sec:counting}

It remains to show that sources, and hence their obstructed images, occupy a positive proportion of the coefficient box. We use the discriminant estimates of Bhargava, Shankar and Wang. Throughout this section we identify a form with its coefficient vector, and for a set $\Omega\subset\R^{N+1}$ and $B>0$ we write $B\Omega$ for the dilate of $\Omega$ by the factor $B$.

\subsection{A sieve for squarefree discriminants}
The following count imposes finitely many congruence conditions and the squarefree condition on the discriminant at all remaining primes.

\begin{proposition}\label{prop:sieve}
Let $N\ge3$ be odd, let $\Omega\subset\R^{N+1}$ be a bounded Jordan measurable set, and let $\mathcal P$ be a finite set of primes. For each $p\in\mathcal P$ fix an integer $k_p\ge1$ and a set $\mathcal C_p$ of residue classes in $(\Z/p^{k_p}\Z)^{N+1}$. Let $V(B)$ be the set of integral binary forms $F\in B\Omega$ of degree $N$ with $F\bmod p^{k_p}\in\mathcal C_p$ for $p\in\mathcal P$ and $p^2\nmid\Delta(F)$ for $p\notin\mathcal P$. Then
\[
 \#V(B)=\vol(\Omega)\prod_p\rho_p\cdot B^{N+1}+o(B^{N+1})\qquad(B\to\infty),
\]
where $\rho_p\coloneqq\#\mathcal C_p/p^{k_p(N+1)}$ for $p\in\mathcal P$, and for $p\notin\mathcal P$ the factor $\rho_p$ is the proportion of classes modulo $p^2$ whose discriminant is not divisible by $p^2$. For $p\notin\mathcal P$ we have $\rho_p>0$ and $\rho_p=1-O_N(p^{-2})$, so the product converges, and it is positive when $\mathcal C_p$ is nonempty for every $p\in\mathcal P$.
\end{proposition}

\begin{proof}
Fix $c_\Omega>0$ with $\Omega\subseteq[-c_\Omega,c_\Omega]^{N+1}$, so that every form in $B\Omega$ has height less than $B_1\coloneqq c_\Omega B+1$. Following \cite{BSW}, for a prime $p$ and a form $F$ with $p^2\mid\Delta(F)$ we say that $p^2$ \emph{strongly divides} $\Delta(F)$ if $p^2\mid\Delta(F+pE)$ for every integral form $E$ of degree $N$, and that it \emph{weakly divides} $\Delta(F)$ otherwise. Bhargava, Shankar and Wang prove that for odd $N\ge3$, every $L>0$ and every $\epsilon>0$, the number of integral forms of height less than $B_1$ whose discriminant is strongly divisible by $q^2$ for every prime divisor $q$ of some squarefree integer greater than $L$ is $O_\epsilon(B_1^{N+1+\epsilon}/L+B_1^{N})$, and that the corresponding number with weak divisibility is $O_\epsilon(B_1^{N+1+\epsilon}/L+B_1^{N+1-1/(2N)+\epsilon})$ \cite[Theorem~5(a),(b)]{BSW}. Applying these bounds with the squarefree integer a single prime, with $L=\sqrt B$ and $\epsilon<1/(2N)$, we find that the number of forms in $B\Omega$ with $p^2\mid\Delta(F)$ for some prime $p>\sqrt B$ is $o(B^{N+1})$.

By \cite[Proposition~A.1]{BSW}, the proportion of classes modulo $p^2$ whose discriminant is divisible by $p^2$ is $O_N(p^{-2})$, so $\rho_p=1-O_N(p^{-2})$ for $p\notin\mathcal P$. Moreover $\rho_p>0$, since a form whose reduction is $Y^N\phi(X/Y)$ for a monic irreducible $\phi\in\F_p[T]$ of degree $N$, which exists by Lemma~\ref{lem:irreducibles}, has discriminant prime to $p$. Now fix $T$ larger than every prime in $\mathcal P$. For $T<p\le\sqrt B$, each class modulo $p^2$ contains $O_\Omega((B/p^2)^{N+1})$ points of $B\Omega$, since $p^2\le B$. Hence the number of forms in $B\Omega$ with $p^2\mid\Delta(F)$ for some $p$ with $T<p\le\sqrt B$ is
\[
 O_{N,\Omega}\Bigl(B^{N+1}\sum_{p>T}p^{-2}\Bigr)=O_{N,\Omega}(B^{N+1}/T).
\]

The conditions at the primes $p\le T$ define a union of residue classes modulo the integer $\prod_{p\in\mathcal P}p^{k_p}\cdot\prod_{p\le T,\ p\notin\mathcal P}p^2$. Since $\Omega$ is bounded and Jordan measurable, the number of integral points of $B\Omega$ in a fixed residue class modulo an integer $R$ is $\vol(\Omega)B^{N+1}/R^{N+1}+o(B^{N+1})$, and by the Chinese remainder theorem the number of forms in $B\Omega$ satisfying the conditions at all $p\le T$ is $\vol(\Omega)\prod_{p\le T}\rho_p\cdot B^{N+1}+o(B^{N+1})$. By the two tail estimates, $\#V(B)$ differs from this by at most $O(B^{N+1}/T)+o(B^{N+1})$. Therefore the upper and lower limits of $\#V(B)/B^{N+1}$ both lie within $O(1/T)$ of $\vol(\Omega)\prod_{p\le T}\rho_p$, and letting $T\to\infty$ proves the asymptotic formula, since the product converges. It is positive when every $\rho_p$ with $p\in\mathcal P$ is positive, since the factors with $p\notin\mathcal P$ are positive and tend to $1$ fast enough.
\end{proof}

\subsection{Proof of the main theorem}
Let $\mathcal S_{m,N}(B)$ be as in Theorem~\ref{thm:main}. We first choose the real region in which the sources are counted.

\begin{lemma}\label{lem:realbox}
Let $c\coloneqq r(N+1)7^N$. There is a nonempty open box $W\subset(-1/c,1/c)^{N+1}$ such that every real form in $BW$, for every $B>0$, has positive leading coefficient and exactly one real root in $\mathbb P^1(\R)$.
\end{lemma}

\begin{proof}
The derivative of $X^N+XY^{N-1}$ with respect to $X$ is $NX^{N-1}+Y^{N-1}$, which is positive on the real unit circle because $N-1$ is even. By compactness of the circle and continuity, there is an open box $W$ around a sufficiently small positive multiple of $X^N+XY^{N-1}$, contained in $(-1/c,1/c)^{N+1}$, on which the leading coefficient is positive and $\partial F/\partial X$ is positive on the unit circle. Both properties are preserved by multiplication by $B>0$, and $\partial F/\partial X$ is then positive on $\R^2\setminus\{0\}$ since it is homogeneous of even degree. Thus $F(T,1)$ is strictly increasing, and it has exactly one real root because its degree is odd. The point $(1:0)$ is not a root since the leading coefficient is nonzero.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}}]
Each substitution $F\mapsto G_d$ is linear and injective over $\Q$, since $r\ne0$ and $\det M_d=4$. Expanding each monomial $X^{N-i}Y^i=x^{N-i}\bigl((d-2)x+4y\bigr)^i$ and using $|d-2|+4\le7$, we obtain $H(G_d)\le cH(F)$ with $c$ as in Lemma~\ref{lem:realbox}.

Let $W$ be as in Lemma~\ref{lem:realbox}. Apply Proposition~\ref{prop:sieve} with $\Omega=W$, with $\mathcal P$ the set of primes $p\le N$, which contains $2$ and $3$, with $k_2=3$ and $\mathcal C_2$ the single class of \ref{S2}, and with $k_p=1$ and $\mathcal C_p$ the single class of \ref{S3} for odd $p\le N$. By Lemma~\ref{lem:realbox} every form counted satisfies \ref{S1}, so $V(B)$ is exactly the set of sources in $BW$, and
\[
 \#V(B)=\kappa B^{N+1}+o(B^{N+1}),\qquad \kappa\coloneqq\vol(W)\prod_p\rho_p>0,
\]
where $\kappa$ is positive because each $\mathcal C_p$ with $p\in\mathcal P$ is a single class. For $F\in V(B)$ all three forms $G_d$ have height less than $B$, all three satisfy the local condition by Lemma~\ref{lem:local}, and at least one has $I_{G_d}^{\Br}=\varnothing$ by Proposition~\ref{prop:obstruction}. Thus every source in $BW$ yields an element of $\mathcal S_{m,N}(B)$. By injectivity, a given form is $G_d$ for at most one source for each $d$, hence arises from at most three sources. Therefore $\#\mathcal S_{m,N}(B)\ge\#V(B)/3$, and
\[
 \liminf_{B\to\infty}\frac{\#\mathcal S_{m,N}(B)}{(2\lfloor B\rfloor+1)^{N+1}}\ge\frac{\kappa}{3\cdot2^{N+1}}>0 .
\]
\end{proof}


\begin{thebibliography}{99}

\bibitem{AB}
S.~Akhtari and M.~Bhargava,
\emph{A positive proportion of Thue equations fail the integral Hasse principle},
Amer. J. Math. \textbf{141} (2019), no.~2, 283--307.

\bibitem{AM}
Axiom Math,
\emph{Local solubility of superelliptic stacky curves},
Hexagon preprint 2701.02513v1 (2027).

\bibitem{B}
M.~Bhargava,
\emph{Most hyperelliptic curves over $\Q$ have no rational points},
arXiv:1308.0395 (2013).

\bibitem{BGW}
M.~Bhargava, B.~H.~Gross and X.~Wang,
\emph{A positive proportion of locally soluble hyperelliptic curves over $\Q$ have no point over any odd degree extension},
with an appendix by T.~Dokchitser and V.~Dokchitser,
J. Amer. Math. Soc. \textbf{30} (2017), no.~2, 451--493.

\bibitem{BP}
M.~Bhargava and B.~Poonen,
\emph{The local-global principle for integral points on stacky curves},
J. Algebraic Geom. \textbf{31} (2022), no.~4, 773--782.

\bibitem{BSW}
M.~Bhargava, A.~Shankar and X.~Wang,
\emph{Squarefree values of polynomial discriminants II},
Forum Math. Pi \textbf{13} (2025), Paper No.~e17.

\bibitem{CDX}
Y.~Cao, C.~Demarche and F.~Xu,
\emph{Comparing descent obstruction and Brauer--Manin obstruction for open varieties},
Trans. Amer. Math. Soc. \textbf{371} (2019), no.~12, 8625--8650.

\bibitem{CTX}
J.-L.~Colliot-Th\'el\`ene and F.~Xu,
\emph{Brauer--Manin obstruction for integral points of homogeneous spaces and representation by integral quadratic forms},
Compos. Math. \textbf{145} (2009), no.~2, 309--363.

\bibitem{DG}
H.~Darmon and A.~Granville,
\emph{On the equations $z^m=F(x,y)$ and $Ax^p+By^q=Cz^r$},
Bull. Lond. Math. Soc. \textbf{27} (1995), no.~6, 513--543.

\bibitem{HS}
D.~Harari and A.~N.~Skorobogatov,
\emph{Descent theory for open varieties},
in \emph{Torsors, \'Etale Homotopy and Applications to Rational Points},
London Math. Soc. Lecture Note Ser. \textbf{405}, Cambridge Univ. Press, Cambridge, 2013, 250--279.

\bibitem{Sa}
T.~Santens,
\emph{The Brauer--Manin obstruction for stacky curves},
arXiv:2210.17184v4 (2026).

\bibitem{Simon}
D.~Simon,
\emph{A ``class group'' obstruction for the equation $Cy^d=F(x,z)$},
J. Th\'eor. Nombres Bordeaux \textbf{20} (2008), no.~3, 811--828.

\bibitem{Sw}
A.~A.~Swaminathan,
\emph{Most odd-degree binary forms fail to primitively represent a square},
Compos. Math. \textbf{160} (2024), no.~3, 481--517; numbering as in arXiv:1910.12409v3.

\bibitem{SwHex}
A.~A.~Swaminathan,
\emph{Rationally soluble conics, power values and integral points on stacky curves},
Hexagon preprint 2612.05607v2 (2026).

\bibitem{Voight}
J.~Voight,
\emph{Quaternion Algebras},
Grad. Texts in Math. \textbf{288}, Springer, Cham, 2021.

\end{thebibliography}
\end{document}